\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{mathtools}
\usepackage{lmodern,amssymb}
\usepackage[width=150mm,height=238mm,hcentering,headsep=6mm,footskip=11mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{23,61,98}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,
  urlcolor=inkblue,bookmarksnumbered=true,pdfencoding=auto,psdextra]{hyperref}
\usepackage{bookmark}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbf C}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\PP}{\mathbf P}
\newcommand{\OO}{\mathcal O}
\newcommand{\cA}{\mathcal A}

\newcommand{\cX}{\mathcal X}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\ii}{\mathrm i}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\Sym}{Sym}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\makeatletter
\renewcommand{\@settitle}{\begin{center}\parbox{.99\textwidth}{\centering\Large\bfseries \@title\par}\end{center}}
\renewcommand{\@setauthors}{\vskip5pt\begin{center}\large
  \href{https://orcid.org/0009-0007-1108-7147}{\authors}\par\end{center}\vskip7pt}
\makeatother

\title[Good reduction and maximal abelian extensions]
{Everywhere good reduction and points\\ over maximal abelian extensions}
\author{Wenxuan Chen}
\thanks{ORCID \href{https://orcid.org/0009-0007-1108-7147}{0009-0007-1108-7147}.}
\date{2 January 2027}
\hypersetup{pdfauthor={Wenxuan Chen},pdflang={en},
  pdftitle={Everywhere good reduction and points over maximal abelian extensions}}
\begin{document}
\begin{abstract}
For every $g\ge4$ we construct principally polarized abelian schemes
of relative dimension $g$ over smooth projective complex curves of
arbitrarily large genus. Every geometric fiber has endomorphism ring
$\mathbf Z$. The generic fiber is geometrically nonisogenous to a
constant abelian variety and has only the zero point over the maximal
abelian extension of the function field. We also construct examples
over projective surfaces of Picard number one. For the generic abelian
variety $A$ with full symplectic level $N\ge3$ over its complex moduli
function field $K_N$, we prove
$A(K_N^{\mathrm{ab}})=A[N^2]$.
The same equality holds on suitable complete surfaces and on very
general curves in specified linear systems on them. The proof controls
ramified points by sections of cyclic quotients and bounds the dimension
of families of such sections independently of the order of the group.
\end{abstract}
\maketitle

\section{Introduction}

Let $K$ be a field of characteristic zero and let $K^{\ab}$ be the
union of all its finite abelian Galois extensions in a chosen
algebraic closure. We construct abelian varieties of every dimension
at least four over complex function fields for which $A(K^{\ab})=0$.
The examples extend to abelian schemes on smooth projective bases.
In particular even at a place of good reduction, ramification in the
field of definition of a point must be accounted for.

\subsection{Curves}
We specify the integral monodromy. Fix $g\ge4$ and a prime
$\ell>2g+3$. Let $W\subset\mathbf F_\ell^{g+1}$ be the hyperplane
of coordinate sum zero. The alternating group $H=\mathfrak A_{g+1}$
acts on $W$ by permutations and on $W\oplus W^\vee$ by the
sum of this action and its dual. Use the natural symplectic
pairing on this direct sum and fix a symplectic basis.
Write $\Gamma$ for the inverse image of $H$ under
$\operatorname{Sp}_{2g}(\Z)\to\operatorname{Sp}_{2g}(\mathbf F_\ell)$.
Monodromy groups below are given up to symplectic change of basis.

\begin{theorem}\label{thm:curve}
For every such $g,\ell$ and every integer $b$ there are a smooth
projective connected complex curve $C$ of genus at least $b$ and a
principally polarized abelian scheme $B\to C$ of relative dimension
$g$ with integral monodromy $\Gamma$ such that
\begin{enumerate}
\item every geometric fiber is simple with endomorphism ring $\Z$,
\item the generic fiber $A$ over $K=\C(C)$ is geometrically
nonisogenous to a constant abelian variety, and
\item $A(K^{\ab})=\{0\}$.
\end{enumerate}
\end{theorem}

The choice of the curve matters. Over a complex projective curve
of genus zero or one, all the torsion of any abelian scheme is
defined over the maximal abelian extension of the function field.
Indeed the finite torsion schemes are \'etale and the fundamental
group of the base is abelian.

Frey and Jarden \cite{FJ} asked whether every nonzero abelian
variety over a number field has infinite rank over the maximal
abelian extension. Petersen \cite[Theorem 1.1]{Pe} proved an
infinite rank theorem over Hilbertian fields for nonzero quotients
of Jacobians of abelian Galois covers of $\PP^1$. Theorem~\ref{thm:curve}
shows that an unrestricted assertion over Hilbertian fields fails
even for abelian varieties with everywhere good reduction. The
number field question remains open.

Dolce and Tropeano \cite[Theorem A]{DT} prove a structure theorem
and finite rank modulo the trace over the maximal abelian extension
unramified over a fixed normal base. For a complex curve this fixes
a finite set outside which ramification is forbidden. Our examples
have trivial point group with all ramification allowed. In
Corollary~\ref{cor:tower} below a related calculation on moduli
allows an entire tower of unramified extensions first.

\subsection{Complete surfaces}
Use a connected full level space $\cA_g(\ell)$, with the Weil
pairing fixed, and let $X^0$ be the quotient by $H$ of its free
locus. The universal family descends to $X^0$. By a very general
point of a complex variety we mean a point outside a countable
union of proper closed algebraic subvarieties.

\begin{theorem}\label{thm:surface}
There is a smooth projective connected surface $S\subset X^0$ of
Picard number one on which integral monodromy identifies $\pi_1(S)$
with $\Gamma$. The restricted principally polarized family satisfies
all three conclusions of Theorem~\ref{thm:curve} with $K=\C(S)$.
For each complex fiber $V$, every quotient of a positive power of
$V$ by an algebraic action of a finite abelian group contains no
rational curves. For any very ample divisor $H_S$ on this surface
the restriction to a very general smooth curve in $|5H_S|$ has
integral monodromy $\Gamma$ and satisfies the same three conclusions.
\end{theorem}

The key feature of the surface is that every integral curve on it
has positive self-intersection. If a point over a cyclic extension
has a primitive character and a prime divisor ramifies, a multiple
of the point specializes to zero along that divisor. The conjugates
give a section of a quotient of a power of the family. Its first
nonzero term along the divisor would contradict seminegativity of
the Lie bundle. After excluding ramification we compute sections
by symplectic group cohomology.

\subsection{Full level}
Write $K_N=\C(\cA_g(N))$ for the function field of a connected
component with a fixed Weil pairing, $N\ge3$, and $A_N$ for the
generic fiber of the universal principally polarized abelian scheme.
We use $A_N[r]$ for the full group of geometric $r$-torsion points.

\begin{theorem}\label{thm:level}
For $g\ge4$ and $N\ge3$ one has
\[
                   A_N(K_N^{\ab})=A_N[N^2].
\]
The equality holds also for the restricted family over the function
field of a suitable smooth projective connected surface of Picard
number one in $\cA_g(N)$. Over $\C(X^0)$ the descended generic fiber
has only the zero point over the maximal abelian extension.
\end{theorem}

Over $K_N$ the group is $A_N[N]$ by Silverberg \cite{Si}, as
recalled in \cite[Theorem 2.8]{FP}. The additional torsion in
Theorem~\ref{thm:level} is explained by commutators in the principal
congruence group. Corollary~\ref{cor:levelcurve} proves the same
$N^2$ formula on very general curves in the indicated surface.

The last step from surfaces to curves involves infinitely many
targets. Graber and Starr \cite[Theorem 1.3]{GS} prove a restriction
theorem for sections of abelian schemes over very general inverse
images of line pairs and, in characteristic zero, conics. Here a point
over a cyclic extension of order $m$ leads to a section of a
quotient of a power of the abelian scheme. The dimension of this
quotient grows with the degree of the cyclotomic field. We prove
that the families of sections on a general hyperplane curve have
dimension at most one for every $m$ (Proposition~\ref{prop:one}).
This lets us use the triangle argument of Graber, Harris, Mazur
and Starr \cite{GHMS} with just five components, and then smooth
the same configuration for all $m$.

\providecommand{\Sp}{\operatorname{Sp}}
\providecommand{\cT}{\mathcal T}
\providecommand{\FF}{\mathbf F}

\section{Fibers to avoid}\label{sec:avoid}

We work over $\C$. A rational curve in a variety means the image
of a nonconstant morphism from $\PP^1$. Call an abelian variety $V$
\emph{admissible} if $\End V=\Z$ and every map $C\to V$ is constant
whenever $C$ is a smooth connected projective curve with an abelian
Galois covering $q:C\to\PP^1$. Write $n_g=g(g+1)/2$ and
$\End^0 V=\End(V)\otimes_\Z\Q$.

\begin{proposition}\label{prop:avoid}
For $g\geq4$ the complement of the admissible locus in $\cA_g$ is
contained in a countable union of closed algebraic subvarieties of
codimension at least three. For every admissible $V$, every $m\geq1$
and every algebraic action of a finite abelian group $G$ on $V^m$,
the quotient $V^m/G$ contains no rational curves.
\end{proposition}

\subsection{Period derivatives}
For a smooth family of curves or polarized abelian varieties, locally
trivialize the rational local system $H^1$. Let $U$ be the space of
holomorphic one-forms at a point, and $Q$ the alternating polarization.
For a tangent vector $\xi$ to the base, the symmetric form
\[
               P_\xi(v,w)=Q(\partial_\xi v,w),\qquad v,w\in U,
\]
uses the derivative of a local Hodge section with initial value $v$,
taken modulo $U$. The plane $U$ is Lagrangian. Thus
$P_\xi(v,U)=0$ is equivalent to vanishing of that derivative modulo $U$.
For abelian varieties the rank of the differential of the moduli map
with full level structure is the dimension of the span of these forms,
by the graph coordinates on Siegel space. For a curve $C$ one has
\begin{equation}\label{eq:KS}
            P_{C,\xi}(\omega,\eta)=l_\xi(\omega\eta),
        \qquad l_\xi\in H^0(C,\omega_C^{\otimes2})^\vee .
\end{equation}
Indeed the derivative in $H^1(C,\OO_C)$ is contraction with the
Kodaira--Spencer class. Pairing with $\eta$ by Serre duality gives
the displayed formula.

Here and below the families for this computation can be taken on
countably many smooth irreducible algebraic bases. Use a fine level
space, Hilbert schemes of embedded smooth curves, and graphs of the
maps, endomorphisms and finite group actions, allowing all Hilbert
polynomials. The equations for homomorphisms, for group actions and
for invariance of the map to $\PP^1$ are constructible conditions,
as are faithfulness, equality of the degree with the group order,
and nonconstancy of a map to the abelian variety. For example, failure
of an identity on a fiber is the image of the open set where the two
sides differ. One stratifies the resulting parameter spaces and works
on their smooth strata. Identities between flat cohomology maps at a
point persist locally. A rank bound on a nonempty analytic open part
of a stratum bounds its algebraic image dimension, since that part
meets the locus of maximal rank. We take the Zariski closures of
individual images and then forget level by a finite map.

\begin{lemma}\label{lem:extra}
For $g\geq2$, varieties in $\cA_g$ with endomorphism ring larger than
$\Z$ lie in a countable union of closed subvarieties of codimension at
least $g-1$.
\end{lemma}
\begin{proof}
Mark a nonscalar endomorphism of $H^1$ coming from an endomorphism
of the abelian variety. A rational scalar preserving the integral
lattice is integral. Being nonscalar persists on the connected stratum
by flatness. For any flat Hodge endomorphism $u$ and its polarization
adjoint $u^\dagger$, differentiation gives
\[
                 P_\xi(uv,w)=P_\xi(v,u^\dagger w).
\]
On $U$ the adjoint is also the Hermitian adjoint for the Hodge metric.
If a nonscalar self-adjoint endomorphism is available, it has at least
two eigenspaces on $U$. A single eigenvalue would be real and the
same on $\bar U$. The possible forms $P_\xi$ are block diagonal, a
condition of codimension at least $g-1$ in $\Sym^2 U^\vee$.

Apply this first to the self-adjoint part of the marked endomorphism.
If that part is scalar, its skew-adjoint part $v$ is nonzero. Apply
the same argument to $v^2$ unless this is scalar. In the latter case
$v^2=-a^2$ with $a>0$ by the positive Hermitian metric. The form
$P_\xi$ pairs only opposite eigenspaces of $v$, with eigenvalues
$\ii a,-\ii a$. Its space has dimension at most $\lfloor g^2/4\rfloor
\leq n_g-(g-1)$. The parameter argument above proves the lemma.
\end{proof}

\begin{lemma}\label{lem:abel}
Among principally polarized $g$-folds with $\End^0 V=\Q$, those
receiving a nonconstant map from some abelian Galois cover of $\PP^1$
lie in a countable union of closed subvarieties of dimension at most
$2g-1$.
\end{lemma}
\begin{proof}
Fix a stratum carrying the cover $q:C\to\PP^1$ with group $G$ and a
map $C\to V$, and a point as in the assertion. The variety $V$ is
simple by complete reducibility, since a proper nonzero abelian
subvariety would give a nontrivial rational idempotent by projection
along its polarization complement. Thus the induced map $J(C)\to V$
is surjective, and pullback gives an injection
$j:H^1(V,\Q)\hookrightarrow H^1(C,\Q)$. Use the given polarizations
to take its adjoint. For every $\delta\in G$, the map
$j^\dagger\delta j$ is a rational Hodge endomorphism and hence a scalar.
Indeed rational Hodge maps in degree one come from homomorphisms of
complex tori up to isogeny, as one sees by clearing denominators on
the lattice. These scalar identities hold on a neighborhood by
flatness. This argument allows the homomorphism out of $J(C)$ to be
arbitrary.

Let $e_\chi$ be the complex character projectors. Since $j^\dagger j$
is invertible by positivity and $\sum_\chi e_\chi=1$, there is a
character with $j^\dagger e_\chi j=c\,1$, $c\ne0$. For the complex
bilinear polarizations, $e_\chi^\dagger=e_{\chi^{-1}}$. Hence
\[
           Q_C(e_{\chi^{-1}}jv,e_\chi jw)=cQ_V(v,w)
\]
on the full cohomology. Both projections of $j$ are injective.
Differentiating in the first argument gives the same equality for
period forms on $U_V$. This uses the flatness of both projected maps.

The two eigensheaves in $q_*\omega_C$ have rank one by the regular
representation over the unramified open set. They are line bundles
on $\PP^1$. Denote by $E,F$ the respective image sheaves generated by
$e_{\chi^{-1}}jU_V,e_\chi jU_V$. They too are line bundles, with
the indicated generating spaces, even if the characters agree.
Multiplication of differentials and \eqref{eq:KS} express $cP_{V,\xi}$
on the two projected spaces by a functional on $H^0(E\otimes F)$.
If a row of $P_{V,\xi}$ vanishes, its vector has zero derivative
modulo $U_V$. Applying the first flat projected map shows that the
projected row pairs to zero with \emph{all} of $U_C$, in particular
with $H^0(F)$. The analogous assertion holds for a column.

Choose projected sections $v$ of $E$ and $w$ of $F$ with disjoint
zero sets. This is possible by generation, first fixing a nonzero
$v$ and then avoiding finitely many hyperplanes. The sequence
\[
    0\longrightarrow\OO_{\PP^1}\xrightarrow{(w,-v)}F\oplus E
            \xrightarrow{(v,w)}E\otimes F\longrightarrow0
\]
is exact, with surjection on global sections on the right. Thus
vanishing of the chosen row and column forces the functional to
vanish. These entries determine the period form and have at most
$2g-1$ degrees of freedom, since they share one entry. This gives
the asserted bound on every stratum meeting the specified locus.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:avoid}]
The two bounds suffice since
$n_g-(2g-1)=(g-1)(g-2)/2\geq3$ and $g-1\geq3$.
For the last assertion pull a map $\PP^1\to V^m/G$ back along the
quotient. The distinct geometric points over the generic point of
$\PP^1$ form a transitive $G$-set $G/J$, including when the map lies
in the branch image. The Galois action commutes with $G$ and thus acts
by translations of the abelian group $G/J$. A lift exists over a
finite abelian extension of $\C(t)$. On its smooth complete curve the
lift extends by properness, and every coordinate is constant.
\end{proof}

\section{Two symplectic group calculations}\label{sec:group}

Put $\Lambda=\Z^{2g}$ with standard symplectic form
$\langle\ ,\ \rangle$ and $V=\Lambda\otimes\Q$. Write
$\Gamma(N)$ for the kernel of reduction modulo $N$ in $\Sp(\Lambda)$.

\begin{lemma}\label{lem:H1}
If $g\geq2$ and $\Delta$ has finite index in $\Sp(\Lambda)$, then
$H^1(\Delta,V)=0$.
\end{lemma}
\begin{proof}
Take $b>0$ divisible by the exponent of the permutation group induced
on the cosets of $\Delta$. Then
\[
               T_v x=x+b\langle x,v\rangle v\qquad(v\in\Lambda)
\]
belongs to $\Delta$. For a cocycle $c$ and independent orthogonal
$v,w$, commutation gives
\[
                  (1-T_v)c(T_w)=(1-T_w)c(T_v).
\]
The two sides lie on distinct lines, so both vanish. As such $w$ span
$v^\perp$, it follows that $c(T_v)=a(v)v$ for $v\ne0$. The identity
$T_{kv}=T_v^{k^2}$ gives $a(kv)=k a(v)$ for nonzero integers $k$.
Set $a(0)=0$ and extend homogeneously to $V$.

For orthogonal independent integral vectors one has
$T_{v+w}T_{v-w}=T_v^2T_w^2$. Their cocycle values lie in the same
isotropic plane, on which all these transformations are trivial.
Comparing the coefficients of $v,w$ gives
$a(v+w)=a(v)+a(w)$. By homogeneity this holds for all orthogonal
rational pairs. For a nonorthogonal pair choose $v',w'$ in its
symplectic complement with
$\langle v',w'\rangle=-\langle v,w\rangle$. Adding the four vectors
in the two orthogonal groupings
$(v+w)+(v'+w')$ and $(v+v')+(w+w')$ gives
\[
   a(v+w)-a(v)-a(w)=-\big(a(v'+w')-a(v')-a(w')\big).
\]
Negating both primed vectors changes only the sign on the right.
Thus $a$ is linear. Subtract the coboundary $\delta x\colon
h\mapsto hx-x$ for $x$ with $b\langle x,v\rangle=a(v)$.
Now $c(T_v)=0$ for all $v$. Applying the cocycle identity to
$hT_v=T_{hv}h$ shows that $c(h)$ is fixed by every $T_{hv}$,
and hence is zero.
\end{proof}

We next choose the group for the examples with trivial point group.
Fix a prime $\ell>2g+3$. In $\FF_\ell^{g+1}$ let $W$ be the
hyperplane of coordinate sum zero. The alternating group
$H=\mathfrak A_{g+1}$ acts on $W\oplus W^\vee$ preserving the
alternating evaluation pairing. Choose a symplectic identification
with $\Lambda/\ell\Lambda$ and put
\begin{equation}\label{eq:group}
            \Gamma=\{h\in\Sp(\Lambda):h\bmod\ell\in H\}.
\end{equation}
The action is faithful and $-I$ is absent, as one sees on the
differences of coordinate vectors. The restriction of the dot
product identifies $W$ with its dual since $\ell\nmid g+1$.
Transitivity leaves no fixed vector on either summand.

\begin{lemma}\label{lem:torsion}
For $g\geq4$ and $N\geq3$ one has
\[
     (V/\Lambda)^{[\Gamma,\Gamma]}=0,\qquad
     (V/\Lambda)^{[\Gamma(N),\Gamma(N)]}
                   =N^{-2}\Lambda/\Lambda .
\]
\end{lemma}
\begin{proof}
For the first equality it suffices to exclude fixed vectors of prime
order $p$. The reduction at $\ell$ is $H$, which is perfect since
$g+1\geq5$. At $p\ne\ell$ the reduction is the full symplectic group.
Indeed symplectic transvections over a prime field lift to integral
ones, with parameter divisible by $\ell$ if $p\ne\ell$.
To recall why they generate, any two nonzero vectors with nonzero
pairing are related by a transvection in the direction of their
difference. An intermediate vector pairing nontrivially with both
handles the other case. After fixing the first basis vector $e$, the
same argument matches two partners $f,f'$ with
$\langle e,f\rangle=\langle e,f'\rangle=1$ using differences in
$e^\perp$. If their pairing vanishes, $f+e$ pairs nontrivially with
both. Induction on the orthogonal complement completes the argument.

On each standard symplectic plane the derived group of
$\operatorname{SL}_2(\FF_p)$ contains a three-cycle for $p=2$,
which fixes no nonzero vector on that plane. For odd $p$ it contains
$-I$. Indeed choose $a^2+b^2=-1$ by intersecting two translates or
reflections of the set of squares, of size $(p+1)/2$. The matrices
\[
         \begin{pmatrix}0&1\\-1&0\end{pmatrix},
           \qquad \begin{pmatrix}a&b\\ b&-a\end{pmatrix}
\]
have determinant one and anticommute. This proves the first equality.

For the second, every commutator is trivial modulo $N^2$. On each
standard plane take
\[
        U=\begin{pmatrix}1&N\\0&1\end{pmatrix},\qquad
        D=\begin{pmatrix}1&0\\N&1\end{pmatrix}.
\]
Then $UDU^{-1}D^{-1}-I=(UD-DU)U^{-1}D^{-1}$ and
$UD-DU=\operatorname{diag}(N^2,-N^2)$. Invariance under these
commutators forces every component to be killed by $N^2$.
\end{proof}

For an abelian scheme over a smooth connected complex variety with
integral monodromy $\Delta$, the torsion over the maximal abelian
extension of the function field identifies with
$(V/\Lambda)^{[\Delta,\Delta]}$. Indeed the finite torsion schemes
are \'etale. Their finite images over the function field agree with
those of the topological fundamental group by normality and the
Riemann existence theorem. The absolute Galois group of the maximal
abelian extension maps to the derived group of each such image.

\section{Complete surfaces in Siegel moduli}\label{sec:slices}

We treat two bases together. One is the connected moduli space
$\cA_g(N)=\Gamma(N)\backslash\mathfrak H_g$ for $N\geq3$, with
fixed value of the symplectic pairing. The other is the quotient
$X^0$ of the free locus for $H$ on $\cA_g(\ell)$. Write $U$ for the
chosen base and $\Delta$ for $\Gamma(N)$ or $\Gamma$, respectively.

\subsection{The family and the free locus}
The universal polarized family at full level is algebraic
\cite[Theorem 4.6 and Corollary 4.7]{Mi}. For clarity, the
representability statement there for level divisible by three
suffices. One can first use level $3N$ and descend to level $N$
by $\Gamma(N)/\Gamma(3N)$, acting freely since $\Gamma(N)$ is
torsion free. Here we use the usual torsion lemma for integral
principal congruence subgroups at level at least three. It follows
by taking a putative element of prime order, writing it as
$I+p^aD$ with $D\not\equiv0\bmod p$ for an odd prime dividing
the level, or with $p=2$ and $a\ge2$ for a power of two, and
expanding that prime power of the matrix. The leading nonzero term
has valuation $a$ for order different from $p$ and $a+1$ for order
$p$, a contradiction.

Changes of marking lift to the family, including for the action of
$H$ at level $\ell$. In lattice coordinates a lift $h$ sends a torus
at $Z$ to the torus at $hZ$ by applying $h$ on homology. Algebraically
these are the isomorphisms given by changing the marking by
precomposition with $h^{-1}$, and uniqueness at full level gives
the composition law. Over the free locus descent is effective. For
example the pullback of the rigidified Poincar\'e bundle by
$(1,\lambda)$, where $\lambda$ is the polarization, is relatively
ample and functorial for polarized isomorphisms. It induces $2\lambda$.
The isomorphism $\lambda$ itself descends, so the polarization remains
principal. Denote the resulting abelian scheme on $U$ by $B$.

\begin{lemma}\label{lem:free}
The complement of the free locus in $\cA_g(\ell)$ has codimension
at least four. For both choices of $U$ the monodromy identifies
$\pi_1(U)$ with $\Delta$, and $\dim_\Q H^2(U,\Q)\leq1$.
\end{lemma}
\begin{proof}
Consider a nonidentity stabilizer element in $\Gamma$ on
$\mathfrak H_g$. Such elements have finite order. Let
$\alpha_1,\ldots,\alpha_g$ denote its eigenvalues on the space of
holomorphic forms of the abelian variety. The tangent representation
is the dual symmetric square, so the codimension of the fixed locus
is the number of $i\leq j$ with $\alpha_i\alpha_j\ne1$, by local
linearization of a finite group action. If $k>0$ eigenvalues differ
from $\pm1$, their squares and their pairings with the other $g-k$
indices already contribute $k+k(g-k)\geq g$.
Otherwise both signs occur, since $-I\notin\Gamma$ and action on the
forms and their conjugates determines the action on the lattice.
The codimension is at least $g-1$. For $g=4$ the only potential
exception has one or three negative signs. This gives an involution
with negative multiplicity two or six on the lattice, also after
reduction at $\ell$. Every nonidentity involution in $\mathfrak A_5$
is a product of two transpositions and has negative multiplicity four
on $W\oplus W^\vee$. Reduction is injective on any stabilizer, since
$\Gamma(\ell)$ is torsion free. This rules out the exception.

Remove these fixed loci from $\mathfrak H_g$. They are locally finite
by proper discontinuity. The remaining domain is simply connected
by transversality of paths and bounding discs, since the original
domain is contractible. The group acting freely above $X^0$ is
$\Gamma$, and the marking description identifies its monodromy with
the defining representation. At full level the same assertion holds
without any deletions. The second rational Betti number of every
full level space here is one \cite[Theorem 5.3]{Pu}. Indeed it is a
classifying space for the principal congruence subgroup. The stable
cohomology has one generator in degree two by Borel
\cite[Section 11.4, p.~267]{Bo}, and degree two is in the range
$k\leq g-1$ of \cite[Theorem 2 in the preprint]{Ts} for every
finite index subgroup in question. Deletion of the fixed loci does
not change this Betti number, again by transversality, using a smooth
stratification. Transfer for the finite \'etale covering of $X^0$
now proves the bound.
\end{proof}

\begin{proposition}\label{prop:slices}
For either base $U$ there is a smooth connected projective surface
$S\subset U$ of Picard number one such that
$\pi_1(S)\to\pi_1(U)$ is an isomorphism and every complex fiber of $B|_S$
is admissible. At some point of $S$ some tangent vector has
invertible period derivative, viewed as a symmetric $g\times g$
matrix. One may also require $S$ to meet each of countably many
prescribed dense Zariski open subsets of $U$.
\end{proposition}
\begin{proof}
The full level space and the quotient $\cA_g(\ell)/H$ are normal
and finite over $\cA_g$. Normalize the projective Satake
compactification of $\cA_g$ in the function field of the chosen
space. This is a finite map. The Satake boundary has codimension $g$
by its stratification by $\cA_j$ for $0\leq j<g$
\cite[Section 1, p.~416]{vdG}. Thus $U$ is open in a projective
variety $\bar U$ with complement of codimension at least four,
using Lemma~\ref{lem:free}.

Embed $\bar U$ by a very ample line bundle and take successive general
hyperplanes down to a threefold $T$. It is smooth and contained in
$U$. At each step the open part is smooth. The hyperplane theorem
of Hamm and L\^e \cite[Theorem 1.1.3(ii), p.~126]{HL} recovers that
open part from the next one up to homotopy by adjoining cells of
real dimension at least the complex dimension before cutting.
This dimension is at least four in all these steps. In particular
\[
        \pi_1(T)\simeq\pi_1(U),\qquad
        H^2(T,\Q)\simeq H^2(U,\Q).
\]
Consequently $T$ has Picard number one, by the first Chern class
and the existence of an ample line bundle. Take a very general smooth
member $S$ of $|\OO_T(d)|$ with $d$ sufficiently large. Then
$\operatorname{Pic}(T)\to\operatorname{Pic}(S)$ is an isomorphism
by Brevik and Nollet \cite[Theorem 1, p.~464]{BN}, since $\OO_T(d)$
is the product of two very ample bundles and
$H^0(T,K_T(d))\ne0$. Thus $S$ has Picard number one. The same
hyperplane theorem applied to this embedding of $T$ gives the
isomorphism on fundamental groups.

To check the simultaneous choices, pull back the countably many
closed exceptional sets of Proposition~\ref{prop:avoid}. Each has
codimension at least three by finiteness over the coarse space on
the larger open before removing stabilizers. Their closures meet a
very general $T$ in at most finitely many points each. The final
surface avoids all these points. At the successive cuts one can also
keep the section from lying in the complement of any of the prescribed
dense opens. All these choices require only countably many exclusions.

Finally, in a local marking the tangent space of $U$ is the full
space of symmetric matrices. At a fixed point of $U$ general
hyperplanes through it cut out general tangent subspaces by very
ampleness. A general such subspace of positive dimension contains an
invertible matrix. This is an algebraic open condition on the
incidence of points and smooth sections, by the Kodaira--Spencer
map. This incidence is irreducible, being obtained from projective
bundles of hyperplanes through a point by restriction to opens.
Thus the condition holds somewhere on a general $T$, and the same
argument on its nonempty open of such points applies to $S$.
\end{proof}

In fact every geometric fiber over $S$ has endomorphism ring $\Z$.
An endomorphism at a geometric point spreads out over a smooth
connected complex variety mapping dominantly to the closure of its
underlying point, by choosing finitely many coefficients over the
residue field and shrinking. At a complex point it is multiplication
by some integer, and this equality persists on the whole connected
parameter space by flatness on integral homology and faithfulness
of the homology representation, hence also in the original fiber.

For any of our bases with monodromy of finite
index in $\Sp(\Lambda)$ a geometric generic endomorphism extends
over a finite \'etale cover of a dense open. Its action on homology
commutes with a subgroup of finite index in $\Sp(\Lambda)$, since
removing a proper algebraic subset induces a surjection on fundamental
groups of smooth varieties. Commuting with every $T_v$ for a common
$b$ as in Lemma~\ref{lem:H1} preserves every rational line. Thus
the action is an integral scalar. This also proves absolute simplicity.
An isogeny from a constant abelian variety would make rational
monodromy trivial after the same kind of base change, which is
impossible.

\section{Ramification and sections on the surface}\label{sec:surface}

In this section $B\to S$ denotes the restriction in
Proposition~\ref{prop:slices}, and $K=\C(S)$. Write
$\cT=\operatorname{Lie}(B/S)$. We shall use both the curvature of
$\cT$ and the absence of rational curves in the fibers of finite
quotients.

\begin{lemma}\label{lem:negative}
For a morphism $f:C\to S$ from a smooth projective connected curve,
every holomorphic line subbundle of $f^*\cT^{\otimes a}$ has degree
at most zero for $a\geq1$. The inequality is strict if the period
derivative along $C$ is invertible at some point.
\end{lemma}
\begin{proof}
The dual of $\cT$ is the bundle of invariant one-forms. Locally in
a symplectic marking its Hodge metric in the normalized frame is a
positive constant times $Y=\operatorname{Im}Z$, where $Z$ is the
period matrix. At a point use a constant change of frame to make
$Y=I$. In a curve parameter $t$ the curvature coefficient of this
metric is
\[
      -\partial_{\bar t}(Y^{-1}\partial_tY)
                =Y_{\bar t}Y_t-Y_{t\bar t}=Y_t^*Y_t .
\]
Indeed $Z$ is symmetric and holomorphic. The curvature of the dual
is seminegative and is strictly negative where $Z_t$ is invertible.
On tensor powers the curvature is the sum over the factors. Passing
to a holomorphic subbundle subtracts the square of the second
fundamental form. Integration of the line bundle curvature gives the
claim, with strictness from a neighborhood of the indicated point.
\end{proof}

\subsection{Vanishing on a divisor}
Let $G$ be a finite group permuting $m$ coordinates and put
$Y=B^m/G$, with fiber products taken over $S$. Such quotients are
projective over $S$, by taking the tensor product of the translates
of a relatively ample bundle and using the invariant graded ring.
Formation of the quotient commutes with passage to fibers by averaging.
Write $0$ for the image of the zero tuple.

Near this section use the local inverse of the relative exponential
map. It gives logarithms $v_1,\ldots,v_m$ of points upstairs near zero
with values in $\cT$. They transform as bundle coordinates. The
holomorphic tensors
\begin{equation}\label{eq:powersums}
             w_a=\sum_{j=1}^m v_j^{\otimes a},\qquad 1\leq a\leq m,
\end{equation}
descend to a neighborhood of the zero section of $Y$, with values
in the pullbacks of $\cT^{\otimes a}$. Indeed the logarithms agree
as germs along zero, the quotient is finite, and the only tuple over
zero is zero. Their common vanishing detects the zero tuple. For any
linear functional on the Lie algebra the scalar power sums vanish,
so Newton's identities give vanishing of every scalar coordinate.

\begin{lemma}\label{lem:divisor}
Suppose that a section $s:S\to Y$ agrees with $0$ on an integral
curve $D\subset S$ with $D^2>0$. Then $s=0$.
\end{lemma}
\begin{proof}
Pull back \eqref{eq:powersums} to a neighborhood of $D$. If some
tensor is nonzero, let $k\geq1$ be its order along $D$. Its first
nonzero term defines a nonzero map
\[
                 \OO_D(kD)\longrightarrow \cT^{\otimes a}|_D .
\]
Here $D$ is a reduced Cartier divisor, and division by its local
equation is valid also at singular points. At each step vanishing
on the smooth dense part gives vanishing on the reduced divisor.
After pullback to the normalization and saturation we obtain a line
subbundle of degree at least $kD^2>0$, contradicting
Lemma~\ref{lem:negative}. Thus all tensors vanish on a neighborhood
of $D$, and the assertion follows by separatedness.
\end{proof}

We will repeatedly use the following relative extension argument.
Let $X\to T$ be a morphism from a normal surface admitting a
resolution whose exceptional fibers are connected unions of
rational curves. Let $Y'\to T$ be proper with no rational curves
in any fiber. Every rational map $X\dashrightarrow Y'$ over $T$
extends. Indeed first resolve $X$ and then resolve the map by
successive point blowups \cite[Tag 0C5H]{St}. The resulting fibers
over points of $X$ are points or connected unions of rational curves.
They map into single fibers of $Y'\to T$, so are contracted.
The reduced graph closure in $X\times_T Y'$ is dominated by the
resolution and is proper and birational over $X$ with finite fibers.
It is therefore isomorphic to $X$ by normality \cite[Tag 0BFP]{St}.
This applies in particular when $X$ is smooth.

\subsection{Reduction to an unramified extension}
For a cyclic group $G=C_m$, let $e_m\in\Q[G]$ be the sum of the
complex character idempotents of order exactly $m$. Then
$me_m\in\Z[G]$ by the trace of roots of unity. We include $m=1$.
If there is a nontorsion point over a finite abelian extension of a
field of characteristic zero, one can find a cyclic subextension
$L$ of some degree $m$ with a nontorsion point $P$ satisfying
\begin{equation}\label{eq:primitive}
            (me_m)P=mP,\qquad
            \sum_{h\in I}hP=0\quad(1\ne I\subseteq G).
\end{equation}
In the sum, $I$ ranges over nontrivial subgroups.
Indeed on the rationalized point group choose a nonzero projection
to a Galois orbit of characters. Multiply its idempotent by the group
order so it belongs to the integral group ring and apply it to the
point. The common kernel of the characters fixes this integral
operator, so the result is defined over the associated cyclic field.
The relations in \eqref{eq:primitive} are exact. They hold in the
group ring after applying that operator, since on each selected
character a nontrivial subgroup of the cyclic quotient has trace
zero. This construction applies to the function fields of both
surfaces and curves below.

\begin{proposition}\label{prop:unramified}
If $B(K^{\ab})$ has a nontorsion point, then a nontorsion point is
defined over the function field of a connected finite \'etale cover
of $S$.
\end{proposition}
\begin{proof}
Take $L/K$ and $P$ as in \eqref{eq:primitive}. Suppose that a prime
divisor $D$ ramifies. At one prolongation of its valuation to $L$
let $I\ne1$ be inertia. By properness all conjugates of $P$ have
reductions, on which inertia acts trivially. Reducing
\eqref{eq:primitive} and all its conjugates shows that every
conjugate of $|I|P$ reduces to zero, since $G$ is abelian.

The ordered tuple of all conjugates of $|I|P$ gives a $K$-point of
$B^m/G$ for the regular permutation action. It extends over $S$
by Proposition~\ref{prop:avoid} and the extension argument above.
It agrees with zero at the generic point of $D$, hence on all of $D$.
Picard number one implies $D^2>0$, since its numerical class is a
positive multiple of an ample class. Lemma~\ref{lem:divisor} forces
the section to be zero. This contradicts nontorsion of $P$. The
normalization in $L$ is therefore unramified in codimension one and
is finite \'etale by purity of the branch locus \cite[Tag 0BMB]{St}.
\end{proof}

\subsection{The unramified part}
Let $S'\to S$ be any connected finite \'etale cover and put
$B'=B\times_S S'$. A rational section extends, since the fibers are
abelian varieties. On $S'$ the analytic exponential sequence is
\[
       0\longrightarrow\mathbb V_{\Z}
       \longrightarrow\operatorname{Lie}(B'/S')
       \longrightarrow (B')^{\rm an}\longrightarrow0 ,
\]
where the terms on the right denote sheaves of holomorphic sections
and $\mathbb V_{\Z}$ is the local system of first integral homology.
The Lie bundle has no nonzero global section. Indeed on a nonempty
open of $S'$ there is an invertible period direction at each point.
Through each such point take a smooth very ample curve with general
tangent there. A nonzero restriction would give, after saturation, a
line subbundle of nonnegative degree, contradicting
Lemma~\ref{lem:negative}. Thus the section vanishes on this open set.

It follows that the section group injects into
$H^1(S',\mathbb V_{\Z})$. With rational coefficients this group
vanishes. In degree one the cohomology with local coefficients is
the cohomology of $\pi_1(S')$ on the fiber, by simple connectivity
of the universal cover. The group $\pi_1(S')$ identifies with a
subgroup of finite index in $\Sp(\Lambda)$ by
Proposition~\ref{prop:slices}, so Lemma~\ref{lem:H1} applies.
The integral group is torsion, as can also be seen using a finite
triangulation. This rules out the conclusion of
Proposition~\ref{prop:unramified}.

\begin{proof}[Proof of Theorem~\ref{thm:surface}]
Choose the surface of Proposition~\ref{prop:slices} in $X^0$.
The preceding argument gives only torsion over $K^{\ab}$.
Lemma~\ref{lem:torsion} excludes all nonzero torsion.
Propositions~\ref{prop:avoid} and~\ref{prop:slices} and the monodromy
argument at the end of Section~\ref{sec:slices} give the remaining
assertions on $S$. We prove the assertion about $|5H_S|$ together
with Theorem~\ref{thm:curve} in Section~\ref{sec:triangles}.
\end{proof}

\section{The point group at full level}\label{sec:level}

\begin{proof}[Proof of Theorem~\ref{thm:level}]
On the surface of Proposition~\ref{prop:slices} in $\cA_g(N)$
the same argument shows that the point group over the maximal
abelian extension is torsion. By Lemma~\ref{lem:torsion} it is
precisely the full group of geometric $N^2$-torsion points.

For either choice of $U$ suppose now that a nontorsion point exists
over a finite abelian extension of $\C(U)$. On a dense open of $U$
spread out its field of definition as a finite \'etale Galois cover
and the point as a section on the cover. For each positive integer
$k$, the closed set on the cover where the $k$-fold multiple vanishes
has proper closed image in this open set, by finiteness and dimension.
In Proposition~\ref{prop:slices} require the surface to meet the
complement of each such image in the open set. Above the generic
point of this surface, every field component gives a nontorsion
point. Each component is abelian over the surface function field,
since a connected component of the restricted torsor is a torsor
under its stabilizer. This contradicts the surface calculation.
Finally the monodromy of $U$ itself was computed in
Lemma~\ref{lem:free}. Applying Lemma~\ref{lem:torsion} on $U$ gives
the precise groups in both cases.
\end{proof}

\begin{corollary}\label{cor:tower}
Let $U=\cA_g(N)$ or $X^0$, let $F=\C(U)$ and let $A$ be the generic
fiber on $U$. Let $F_\infty$ be the compositum of the function fields
of all connected finite \'etale covers of $U$ in $\overline F$.
Then
\[
       F_\infty=F(A_{\rm tors}),\qquad
       A(F_\infty^{\ab})=A(F_\infty)=A(\overline F)_{\rm tors}.
\]
Here $F_\infty^{\ab}$ is the maximal abelian extension \emph{of}
$F_\infty$, with arbitrary ramification. A finite abelian extension
of $F_\infty$ need not be abelian over $F$. More precisely, for a
connected finite \'etale cover $U'\to U$ with field $F'$ and
monodromy $\Delta'$,
\[
       A((F')^{\ab})=(V/\Lambda)^{[\Delta',\Delta']}
\]
under the identification of geometric torsion with $V/\Lambda$.
This group is finite.
\end{corollary}
\begin{proof}
Take $M$ divisible by the original level $N$ or $\ell$. Over $U$,
the connected cover given by $\Gamma(M)$ is the corresponding open
in full level $M$, with function field $K_M$. By
Lemma~\ref{lem:free}, $\Gamma(M)$ is the kernel of the monodromy
on $A[M]$, so $K_M=F(A[M])$ in compatible markings. These covers
are cofinal among all connected finite \'etale covers. Indeed any
subgroup of finite index in $\pi_1(U)$ has finite index in
$\Sp_{2g}(\Z)$. It contains a principal congruence subgroup by
Bass, Milnor and Serre \cite[Theorem 14.1]{BMS}, applied over
$\Q$ at the real place. We may increase its level by a multiple.
This proves the field equality by the Riemann existence theorem.

For a given $F'$ choose $M$ with $F'\subset K_M$.
The composite of a finite abelian extension of $F'$ with $K_M$
is abelian over $K_M$. Theorem~\ref{thm:level} therefore puts
all the points over $(F')^{\ab}$ in $A[M^2]$. The torsion calculation
following Lemma~\ref{lem:torsion} gives the asserted equality.

Finally every finite abelian extension of $F_\infty$ is generated by
finitely many radicals. The Galois group acts on the extension as a
commuting family of diagonalizable operators, since $F_\infty$
contains all roots of unity. Each eigenvector raised to the exponent
of the group lies in $F_\infty$. Given a point over the extension,
choose a common finite level containing those powers and the coefficients
expressing its coordinates in an eigenbasis. Adjoining the required
roots gives a finite abelian extension of that level. The point is
therefore torsion, and all geometric torsion is already in $F_\infty$.
\end{proof}

\section{A uniform bound for families of sections}\label{sec:families}

For the remainder of the proof take the surface in $X^0$, so
$B(\C(S)^{\ab})=0$. Fix a very ample divisor $H_S$ on $S$ and put
$\mathcal P=|H_S|$. A general member $C_0$ is smooth and connected
and has a point with invertible period derivative. This last assertion
follows by the incidence argument of Proposition~\ref{prop:slices},
using the open set of points of $S$ with an invertible direction.
In particular all the line subbundles in
Lemma~\ref{lem:negative} have strictly negative degree on $C_0$.

For $G=C_m$ acting regularly on the index set of the factors put
\[
                   W_m=(me_m)B^m,\qquad Z_m=W_m/G .
\]
Here $me_m$ is the integral operator in \eqref{eq:primitive}.
Its image is an abelian subscheme by Smith normal form of the integer
matrix. In particular each fiber of $W_m$ is isomorphic to a power
of the corresponding fiber of $B$. The quotient $Z_m$ is a closed
subscheme of $B^m/G$, by exactness of the invariants functor, and
its fibers contain no rational curves.
Its only rational section over $S$ is zero. Indeed the geometric
lifts at the generic point form a transitive $G$-set. As in
Proposition~\ref{prop:avoid} they are defined over a finite abelian
extension, and each coordinate is zero by
Theorem~\ref{thm:surface}.

Conversely, suppose a smooth connected curve $C\subset S$ admits
a nontorsion point over $\C(C)^{\ab}$ on the restricted family.
Apply \eqref{eq:primitive} and form the tuple $(hP)_{h\in G}$.
Acting by $me_m$ on its indices gives $m$ times the tuple, since
$e_m$ is unchanged by inversion. Thus the latter multiple lies in
$W_m$ and defines a nonzero section of $Z_m$ over $C$ by properness.
It suffices to exclude nonzero sections of all $Z_m$ on one smooth
curve. The dimension of the targets grows with $m$. The bound on
their families of sections will be independent of $m$.

\begin{lemma}\label{lem:evaluation}
Let $Y\to D$ be projective over a smooth projective connected curve,
with no rational curves in its fibers. There are at most countably
many sections with a prescribed value at a single point of $D$.
On any finite type space of distinct sections, evaluation at that
point is quasi-finite.
\end{lemma}
\begin{proof}
The graphs of sections are parametrized by countably many schemes
of finite type, using the open graph loci in Hilbert schemes and
imposing the section identity. A positive-dimensional reduced family
in one evaluation fiber would give a varying family over an open
part of a smooth projective connected parameter curve $T$. The
rational map $D\times T\dashrightarrow Y$ over $D$ extends everywhere
by the surface extension argument of Section~\ref{sec:surface}.
The degree of the pullback of a relatively ample bundle on each
$\{y\}\times T$ is independent of $y$. It is zero at the prescribed
point, so every such copy of $T$ is contracted. This contradicts
variation. Thus each finite type evaluation fiber is finite.
\end{proof}

\begin{proposition}\label{prop:one}
For $C_0$ as above and every $m\geq1$, each irreducible component
of the scheme of sections of $Z_m|_{C_0}\to C_0$ has dimension at
most one.
\end{proposition}
\begin{proof}
Work on a smooth dense open $P$ of the reduction of a component
of positive dimension. The fixed subgroup in $W_m$ of any nonidentity
$h\in G$ is finite over $S$, since $1-h$ is invertible on the
primitive rational representation. A general section therefore meets
the free locus at the generic point of $C_0$. Otherwise evaluation at
a point would put a dense set of parameters in a finite set of values,
contrary to Lemma~\ref{lem:evaluation}.

Pull the finite map $W_m\to Z_m$ back along the universal section
on $C_0\times P$. After shrinking $P$ and making a generically finite
dominant base change, still denoted by $P$, we obtain
\[
             p:\cX\longrightarrow C_0\times P,\qquad
             F:\cX\longrightarrow W_m|_{C_0}.
\]
The fibers $X_s$ over $s\in P$ are smooth projective curves, possibly
disconnected. The map $p_s:X_s\to C_0$ is generically a $G$-torsor,
and $F$ is equivariant. To obtain these data, normalize the geometric
generic cover in its generic torsor, retaining all components.
The map to $W_m$ extends by properness. Mark the distinct branch
points and their preimages. All these data descend to a finite
extension of the parameter function field and spread out over an
open set. Smoothness of the source curves, finiteness of the maps,
disjointness of markings and their ramification indices persist
after shrinking. We may take the parameter base change finite
\'etale on the resulting opens. Evaluation remains quasi-finite.

\smallskip
\noindent\emph{Differentiation at moving branch points.}
On a fiber at $s$ let $R$ be the reduced branch divisor, of degree
$r$. For a faithful character $\chi$ of $G$ write
\[
                \mathcal L_\chi=(p_{s*}\OO_{X_s})_\chi ,
\]
using the pullback action on functions. This is a line bundle by the
regular representation at the generic point. Near a marked branch
point of index $e_i$ use a coordinate $t$ on $C_0$ and a coordinate
$z$ upstairs with
\[
                 t=b_i(s)+z^{e_i}.
\]
This expression works in the family by extracting a local root of the
unit in the ramification equation. Let the inertia generator acting
by $z\mapsto\zeta_{e_i}z$ have character value $\zeta_{e_i}^{a_i}$,
$0<a_i<e_i$. A local generator of $\mathcal L_\chi$ on this branch
is $z^{a_i}$, with values on the other branches determined by
equivariance. The multiplication map
$\mathcal L_\chi^{\otimes m}\to\OO_{C_0}$ has vanishing order
$ma_i/e_i$ at this point and no zeros off $R$. Hence
\[
           \deg\mathcal L_\chi=-\sum_i a_i/e_i .
\]
The inertia data are constant on our connected parameter open.
Replace $\chi$ by $\chi^{-1}$ if needed to obtain
$2\deg\mathcal L_\chi+r\leq0$ throughout. For $m=1$ take the
trivial character and $R=0$.

Write $F_1$ for the identity coordinate of $F$. Away from the branch
divisor lift $\xi\in T_sP$ uniquely with the point of $C_0$ fixed.
Apply $dF_1$ to that lift, translate to the origin of the fiber
and take the $\chi$-part by the operator
$\sum_{h\in G}\chi(h)^{-1}h^*$. The resulting vector is a section
\[
           w_\xi\in H^0(C_0,\cT|_{C_0}\otimes\mathcal L_\chi(R)).
\]
Indeed the lifted field near the $i$-th branch point is
\[
                 \partial_\xi-
               \frac{db_i(\xi)}{e_i z^{e_i-1}}\partial_z .
\]
One can evaluate local lifts of relative invariant forms on this
field, independently of the choice of lift because the base
coordinate is fixed. Among negative powers of $z$ only
$z^{a_i-e_i}$ can occur in the character component. Its coefficient
is $db_i(\xi)$ times a vector independent of $\xi$, including after
summing contributions from the branches over this point. The polar
parts are therefore collinear. Taking a wedge cancels the double
pole and gives
\begin{equation}\label{eq:wedge}
      w_\xi\wedge w_{\xi'}\in
      H^0\big(C_0,(\textstyle\bigwedge^2\cT)|_{C_0}
                        \otimes\mathcal L_\chi^{\otimes2}(R)\big)=0 .
\end{equation}
In fact the line bundle on the right of the tensor product has
nonpositive degree. A nonzero section would yield, after saturation,
a line subbundle of nonnegative degree in $\cT^{\otimes2}|_{C_0}$,
contrary to Lemma~\ref{lem:negative}.

\smallskip
\noindent\emph{Evaluation in one abelian variety.}
Fix $y\in C_0$ outside the branch set of a general member, shrinking
$P$ so it stays unramified there. Let $P'$ be a connected component
of $p^{-1}(\{y\}\times P)$, finite \'etale and surjective over $P$,
and let $v:P'\to W_{m,y}$ be induced by $F$. Denote the coordinate
projection $W_{m,y}\to B_y$ at the identity by $\operatorname{pr}_1$. The forms
\[
            \omega_\eta=\sum_{h\in G}\chi(h)^{-1}
                               h^*\operatorname{pr}_1^*\eta,\qquad
            \eta\in H^0(B_y,\Omega^1_{B_y}),
\]
span a $g$-dimensional eigenspace of invariant one-forms. Indeed
the primitive part of the regular representation contains $\chi$
once, and the Fourier sum of the identity coordinate is nonzero
on its corresponding eigenspace. Evaluating $v^*\omega_\eta$ on a
tangent vector over $\xi$ pairs $\eta$ with $w_\xi$ evaluated at
the chosen lift of $y$. Thus \eqref{eq:wedge} implies
$v^*\omega_\eta\wedge v^*\omega_{\eta'}=0$ for all $\eta,\eta'$.

No nonzero form of this eigenspace vanishes on a positive-dimensional
abelian subvariety. Otherwise it vanishes on the sum of all its
$G$-translates. This sum is the whole $W_{m,y}$, since $B_y$ is
simple with $\End^0 B_y=\Q$ and
\[
           \Hom^0(B_y,W_{m,y})\simeq e_m\Q[G]\simeq\Q(\zeta_m)
\]
is an irreducible rational $G$-module. Here
$\Hom^0=\Hom\otimes_\Z\Q$ and the last field is viewed as a module
by multiplication. Complete reducibility identifies a nonzero
$G$-stable abelian subvariety with a nonzero submodule. It follows
that a nonconstant map from a smooth connected algebraic variety to
$W_{m,y}$ cannot kill a nonzero such form. Indeed one can restrict
to a curve on which the map varies, complete its normalization, and
use the induced map from its Jacobian.

If $v$ is nonconstant, pull back two independent forms of this
eigenspace. Their pullbacks $\alpha,\beta$ are linearly independent
over $\C$ by the preceding paragraph. Their wedge vanishes, so
$\beta=u\alpha$ for a nonconstant rational function $u$ on $P'$.
The forms are closed, hence $du\wedge\alpha=0$. On the smooth
open where $u$ is submersive, $\alpha$ vanishes along its fibers.
The same paragraph applied to each smooth fiber component makes
$v$ constant there. Thus $\dim v(P')\leq1$, also true for a constant
map. Projection to $Z_{m,y}$ is finite and evaluation is quasi-finite
by Lemma~\ref{lem:evaluation}. Consequently $\dim P\leq1$.
\end{proof}

\section{Two triangles and a smooth curve}\label{sec:triangles}

We adapt the triangle argument of Graber, Harris, Mazur and Starr
\cite[Lemmas 3.6 and 3.9 in the preprint]{GHMS}. We need simultaneous
control of a countable collection of targets of unbounded dimension.
Proposition~\ref{prop:one} makes two triangles with a common side
sufficient for all of them.

\begin{lemma}\label{lem:triangle}
Let $Y\to S$ be projective with no rational curves in any fiber.
Suppose the zero section is its only rational section over $S$.
Fix a smooth connected $C_0\in\mathcal P$ and a section
$\sigma\ne0$ on $C_0$. For a very general pair
$(C_1,C_2)\in\mathcal P^2$ there are no sections on $C_1,C_2$
that agree with $\sigma$ and with one another at all pairwise
intersections.
\end{lemma}
\begin{proof}
Choose $q\in C_0$ with $z=\sigma(q)\ne0(q)$. Take a general pencil
in $\mathcal P$ through $q$, with general member $L_t$ smooth and
connected. We can require that its base locus meet $C_0$ only at
$q$, and that the general member meet $C_0$ transversely, also at
$q$. These assertions follow by very ampleness and Bertini applied
off $q$, with independent tangent conditions at $q$.

Consider all sections over smooth connected $L_t$ taking the value
$z$ at $q$. For each $t$ there are at most countably many, by
Lemma~\ref{lem:evaluation}. The relative graph schemes therefore
give countably many irreducible parameter spaces of dimension at
most one. Let $\Omega_j\subset Y$ be the closures of the images of
the corresponding universal sections. Each contains $z$ and has
dimension at most two. We take irreducible images, as the universal
curve over an irreducible parameter space has smooth connected
fibers. If $\Omega_j$ dominates $S$, its degree over $S$ is at least
two. Otherwise it would be the closure of the unique rational section,
which is the image of the regular zero section and misses $z$.

Choose a very general $C_2\in\mathcal P$ avoiding the base locus of
the pencil and transverse to $C_0$. No section over $C_2$ can be
contained in any $\Omega_j$. For a nondominant $\Omega_j$ we simply
avoid containment of $C_2$ in its projection. For a dominant one,
restrict to an open set of $S$ where $\Omega_j$ is finite \'etale.
The inverse image of the general hyperplane section of this open
set is irreducible by Bertini \cite[Tag 0G4F]{St}. Indeed the system
is base point free there, and two hyperplanes through a point meet
in codimension two upstairs, with a third hyperplane missing that
point. The restricted cover of degree at least two cannot have a
section on the open curve.

There are only countably many possible sections on $C_2$ compatible
with $\sigma$, by prescribing the value at one point of $C_0\cap C_2$.
Each meets each $\Omega_j$ in finitely many points. Choose
$x\in C_2$ outside all these intersections, viewed on $C_2$.
The pencil restricts to a nonconstant map on $C_2$ since it is base
point free there and has positive degree. We can thus also arrange
that its member $C_1$ through $x$ be smooth, connected and transverse
to $C_0,C_2$, with no triple point. This excludes finitely many
pencil parameters, including the images of $C_0\cap C_2$.
Any compatible section on $C_1$ passes through $z$ and has its value
at $x$ in some $\Omega_j$, which is impossible for the section on
$C_2$. This gives one configuration with no compatible sections.

To pass to very general pairs, work on the parameter open of smooth
transverse configurations without triple points. For fixed graph
polynomials the existence of compatible sections is constructible,
using the finite \'etale schemes of intersection points. If such a
locus were dense, it would contain an open set. Specialize from this
open set to our configuration along a smooth parameter curve, taking
a finite base change and normalization to define the two sections
over its generic point. Such a curve is obtained by taking a general
curve through the configuration, and the finite extension by taking
a closed point of the parameter fiber of the sections. Each of the two
families of moving curves is smooth over the parameter curve, even
after this base change. By the extension argument in
Section~\ref{sec:surface} the rational maps from the two smooth total
surfaces to $Y$ extend everywhere over $S$. All intersection
equalities persist along the finite \'etale schemes of intersections.
This contradicts the chosen configuration and proves the lemma.
\end{proof}

\begin{proposition}\label{prop:five}
For very general $C_0,\ldots,C_4$ in $\mathcal P$, the nodal curve
$C_*=C_0+\cdots+C_4$ has only the zero section of $Z_m|_{C_*}$,
simultaneously for every $m\geq1$.
\end{proposition}
\begin{proof}
First fix $m$ and a general $C_0$ as in
Proposition~\ref{prop:one}. Let $b=\dim(\mathcal P^2)$.
For a fixed nonzero $\sigma$ on $C_0$ the compatible pairs in
Lemma~\ref{lem:triangle} lie in a countable union of proper closed
subsets of $\mathcal P^2$. In particular each constructible family
of such pairs has dimension at most $b-1$, since a nonempty open
over $\C$ cannot be covered by countably many proper closed subsets.
Require compatibility with the same $\sigma$ for both $(C_1,C_2)$
and $(C_3,C_4)$. In each of the countably many constructible
incidences, recording $\sigma$ and the four curves but forgetting
the other sections, the fibers over $\sigma$ have dimension at most
$2b-2$. By Proposition~\ref{prop:one} the image in $\mathcal P^4$
has dimension at most $2b-1$. A very general quadruple therefore
allows only the zero restriction on $C_0$.

The same conclusion holds with $C_0$ variable. Indeed a dense
constructible set of exceptions in $\mathcal P^5$ would contain an
open subset, giving a dense family of exceptions for a general
fixed $C_0$. Here again the incidences are constructible for each
choice of graph polynomials. Using each of the five curves in turn as
the distinguished one, and taking the countable intersection over
$m$, proves the assertion. We may impose at the same time smoothness
and connectedness of all components, pairwise transversality,
absence of triple points and the strict negativity condition of
Lemma~\ref{lem:negative} on every component.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:curve}]
Fix a configuration of Proposition~\ref{prop:five} with the stated
negativity. For a fixed $m$ and a fixed graph polynomial, suppose
the constructible image of the space of nonzero sections of $Z_m$
over smooth members of $|5H_S|$ is dense in that system.
Join $C_*$ to a general member by a pencil,
taking the other generator to avoid every node of $C_*$. The
generic curve of the pencil has a nonzero section after finite
extension of the parameter field. Indeed the chosen pencil meets
the open set in the constructible image, and we take a closed point
in the parameter space of sections over the generic curve.

After finite base change and normalization choose a parameter $t$
at a point above the special member. The total surface of the family
near that member is smooth away from the nodes. At each node it has
analytic equation
\[
                               xy=t^e
\]
where $e$ is the ramification index. Indeed the two local branches
give parameters $x,y$ on $S$, and the second pencil generator is
a unit at the node. After base change the equation is therefore
$xy=t^e u(x,y,t)$ with $u$ a unit. Replacing $x$ by $x/u$ is a
local analytic change of coordinates. This surface is normal, and resolution adds
only rational curves. For example blowing up a singular point leaves
in the $t$-chart the same equation with exponent $e-2$, and the
other charts are smooth. The exceptional curve is a conic or a
union of lines. By the extension argument of
Section~\ref{sec:surface}, the rational map to $Z_m$ extends across
the special fiber over $S$. Its restriction to $C_*$ is zero by
Proposition~\ref{prop:five}.

We must exclude specialization of a nonzero section to zero.
On a neighborhood of the special fiber pull back the tensors
\eqref{eq:powersums} from $B^m/G$ along this extended map. They
vanish on $C_*$. If one is nonzero as a germ along $C_*$, divide by
the largest common power of $t$ to obtain a section whose restriction
to $C_*$ is nonzero. Indeed $t$ is a nonzerodivisor and the special
fiber is reduced with ideal $(t)$, also at the nodes. Division thus
glues on the neighborhood, and finite order follows by Krull's
intersection theorem at a point with nonzero germ. The restriction
must be nonzero on some component,
giving a nonzero section of $\cT^{\otimes a}|_{C_i}$. Its saturation
would contradict the strict inequality in
Lemma~\ref{lem:negative}. Therefore all tensors are zero near the
special fiber. Newton's identities now force the section to be
identically zero there and hence at the generic point, a contradiction.

There are countably many graph polynomials and countably many $m$.
Thus a very general smooth connected $C\in|5H_S|$ has only the zero
section for all the $Z_m$. The reduction in
Section~\ref{sec:families} excludes nontorsion points over
$\C(C)^{\ab}$. The map $\pi_1(C)\to\pi_1(S)$ is surjective by the
hyperplane theorem, so the integral monodromy remains $\Gamma$.
Lemma~\ref{lem:torsion} excludes every nonzero torsion point.
The family is an abelian scheme on the whole curve, every fiber is
admissible and the monodromy argument of Section~\ref{sec:slices}
applies. Finally replacing $H_S$ by arbitrarily high multiples of
a fixed very ample class makes the genus tend to infinity by
adjunction.
\end{proof}

\begin{corollary}\label{cor:levelcurve}
Take instead a surface of Proposition~\ref{prop:slices} in
$\cA_g(N)$, $N\geq3$. For a very general smooth curve
$C\in|5H_S|$ the restriction $A$ of the universal family to
the generic point of $C$ satisfies
\[
                   A\big(\C(C)^{\ab}\big)=A[N^2].
\]
\end{corollary}
\begin{proof}
Section~\ref{sec:level} gives the equality over the surface.
Consequently every rational section of $Z_m$ over $S$ takes values
in $W_m[N^2]/G$. Indeed its generic lifts are defined over an abelian
extension, and the section extends by the absence of rational curves.
This quotient is finite \'etale over $S$, as one sees after trivializing
the torsion. Since $S$ is connected, such a section is determined by
its value in any one geometric fiber. There are thus only finitely
many global sections for each $m$.

Proposition~\ref{prop:one} still applies, since its proof uses only
admissibility and strict negativity. In Lemma~\ref{lem:triangle}
fix a section on $C_0$ which is not the restriction of a global
section. Choose $q$ so that its value differs from the values of
all the finitely many global sections. Again every dominant
$\Omega_j$ through this value has degree at least two, so the
argument is unchanged. In the dimension count of
Proposition~\ref{prop:five} omit precisely the finitely many global
restrictions on the fixed component. It follows that every section
on the resulting $C_*$ restricts on each component to a global
torsion section. In particular multiplication by $N^2$, which
commutes with $G$, sends it to zero on $C_*$.

If a constructible family of sections whose $N^2$-multiples are
nonzero dominated the smooth members of $|5H_S|$, specialize as
above and apply \eqref{eq:powersums} to the $N^2$-multiple. Its
vanishing on $C_*$ forces vanishing generically, a contradiction.
Thus the tuple of a primitive nontorsion point is excluded for
every $m$ on a very general curve. The monodromy is $\Gamma(N)$
by the hyperplane theorem, and Lemma~\ref{lem:torsion} finishes
the proof.
\end{proof}

\begin{remark}
The curve, abelian scheme and polarization in Theorem~\ref{thm:curve}
can be defined together over a finitely generated subfield of $\C$.
The vanishing of the point group over the maximal abelian extension
holds over the resulting function field as well. A nonzero point over
a finite abelian extension would remain nonzero on a field component
after extension of constants to $\C$, and that component is still
abelian over the complex function field. The function field in this
argument has positive transcendence degree.
\end{remark}

\end{document}